\documentclass[11pt]{article}
\usepackage[a4paper,margin=29mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,microtype}
\usepackage[hidelinks,pdfencoding=auto]{hyperref}
\usepackage{bookmark}
\hypersetup{pdfauthor={Obinna Okechukwu},pdftitle={A solution of Erdős’s four questions on irreducible covering sets},pdfkeywords={covering systems, irreducible covering sets, arithmetic progressions, smooth numbers}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\Z}{\mathbb Z}
\newcommand{\E}{\mathbb E}
\newcommand{\eps}{\varepsilon}
\newcommand{\ind}{\mathbf 1}
\newcommand{\A}{\mathcal A}
\DeclareMathOperator{\lcm}{lcm}
\DeclareMathOperator{\ord}{ord}
\title{A solution of Erd\H os's four questions on irreducible covering sets}
\author{Obinna Okechukwu}
\date{}
\begin{document}
\maketitle
\begin{abstract}
 Erd\H os (1980) asked four questions about irreducible covering sets, the finite sets of distinct moduli that admit a covering of the integers but lose this property when any modulus is deleted, even if all residues may be reassigned (Erd\H os Problem \#1189). He asked how many such sets of size $k$ there are, how small and how large their greatest modulus can be, whether infinitely many integers have their divisors greater than one forming such a set, and how large their reciprocal sum can be. We answer all four, recovering Sun's positive answer to the third. For sets of size $k$, the least possible greatest modulus is asymptotic to $k/(1-\log 2)$, improving Pickhardt's bound $O(k\log^2 k)$, and the maximum reciprocal sum is asymptotic to $(3/2-\log 2)\log k$, attaining \"Ozt\"urk's upper constant. The same constant holds when a bound on the moduli replaces the size. A finite recurrence enumerates the sets and computes their extrema exactly. We classify the sets attaining the greatest possible modulus. We estimate the logarithm of the number of sets of size $k$ to within $O(k\log k)$ by an explicit sum over prime powers, and find its asymptotic at each fixed interior density under a bound on the moduli. The proofs use the fact that congruences can force a digit of every integer escaping them, so later congruences can inspect this digit without losing any of those integers.
 All 24 numbered results and the four statements of Erd\H os Problem \#1189 in Formal Conjectures have been formally verified in Lean.
\end{abstract}


\section{Introduction}

How many different moduli can be indispensable in a covering of the integers if none exceeds $x$? The answer is at most the number of integers up to $x$ with no prime factor greater than $\sqrt x$. We shall see that almost this many can be indispensable together, even if after a deletion we are free to start afresh with all the residues.

A finite set $S$ of integers greater than one is a \emph{covering set} if there are residues $a_n$ for which
\[
                 \Z=\bigcup_{n\in S}(a_n+n\Z).
\]
It is \emph{irreducible} if no proper subset is a covering set. A minimal covering system requires only that deleting a class destroy the displayed covering. Benyovszky \cite{Ben} shows that for distinct moduli the two notions agree through ten moduli and diverge at every size from eleven onwards. Throughout we count a set of moduli once, however many assignments realize it.

For the wider theory of covering systems see Balister's survey \cite{Survey}. Erd\H os \cite[p.~95]{Erdos} asked for the number $I(k)$ of irreducible sets of size $k$, the least and greatest possible values $m(k),M(k)$ of their largest member, and whether infinitely many integers have their divisors greater than one forming such a set. He also asked for the count and the maximum of
\[
                       w(S)=\sum_{n\in S}\frac1n
\]
when $\max S\le x$ and the size is free. Write $R_{\le x}$ for this maximum and $R(k)$ for the maximum at fixed size in Problem~\#1189 \cite{Bloom}. All logarithms are natural.

Consider the example $\{2,3,4,6,12\}$ of Erd\H os. Only 4 and 12 inspect the second binary digit. If an integer escapes the classes at 2, 3 and 6, so does the integer obtained by flipping that digit while keeping its residue modulo 3. One of the two must be caught at 4 and the other at 12. Together the two classes therefore impose one condition on the remaining digits, a second condition modulo 6. The three conditions involving 3 now reduce to a second condition modulo 2, and the two binary conditions cover everything.

Read in reverse, this argument explains how to distinguish moduli. At a digit with $p$ possible values, $p-1$ congruences can always be avoided. If they exclude different values they force the digit of every escaping integer. A later congruence can then acquire a new prime factor without losing a single integer it needs to cover. To use nearly all available moduli we shall force the same digit under many different choices of the other primes.

\subsection{The extremal values}

Snyder \cite[Minimum modulus]{Snyder} obtained $m(k)\ll k(\log k)^6$. Pickhardt and the Paratelligent Research Agent \cite[Theorem~1.1]{Pickhardt} obtained $m(k)\ll k(\log k)^2$. Put
\[
                        c=1-\log 2,\qquad r=\tfrac32-\log 2 .
\]
\begin{theorem}\label{main}
As $k$ and $x$ tend to infinity,
\[
             m(k)\sim k/c,\qquad R(k)\sim r\log k,\qquad
             R_{\le x}\sim r\log x .
\]
More precisely, for every $0<\eps<c/2$, all sufficiently large integers $x$ and every integer $\eps x\le k\le(c-\eps)x$, there is an irreducible $k$-set $S$ with
\[
             \max S\le x,\qquad w(S)\ge(r-\eps)\log x .
\]
\end{theorem}

The two constants measure the same set in different ways. For minimal systems with fixed residues, Martins \cite{Martins} used the same prime cutoff in Problem~\#1188. The construction in \cite{Cut} attains the density $c$ for that problem by giving classes private integers. Reassignment may destroy these witnesses. Our construction forces the rows for every assignment and every prescribed size in the stated interval. A used prime $p$ must divide at least $p$ moduli, of which at most $\lfloor x/p\rfloor$ are available. Removing multiples of primes above $\sqrt x$ costs a proportion $\log 2+o(1)$ of the integers. The corresponding proportion of the harmonic sum is only $\log 2-1/2+o(1)$. To attain both bounds one must retain integers far below $x$ as well as nearly all those near $x$.

For the exact answers define
\[
       F(N)=\sum_{p^j\mid N,\ j\ge1}(p-1),\qquad
       V_k=\{n>1:F(n)\le k-1\},
\]
where $p$ always denotes a prime. Let $\mathcal C(V)$ be the family of minimal coverable subsets of a finite set $V$.
\begin{theorem}\label{exact}
The finite recurrence \eqref{rec} computes $\mathcal C(V)$ with a covering assignment for each member. For $k\ge5$ form the polynomial in $u$ and rational powers of $v$
\[
 Q_k(u,v)=\sum_{\substack{S\in\mathcal C(V_k)\\ |S|=k}}u^{\max S}v^{w(S)}.
\]
Then
\[
\begin{aligned}
 I(k)&=Q_k(1,1),& m(k)&=\ord_u Q_k(u,1),\\
 M(k)&=\deg_u Q_k(u,1),& R(k)&=\deg_v Q_k(1,v).
\end{aligned}
\]
Here the order is the least exponent with nonzero coefficient.
\end{theorem}
This gives exact recursive enumeration. The families of Boolean functions in the recurrence can be very large.

The order $R(k)\asymp\log k$ was obtained in \cite[Reciprocal sum]{Snyder}, \cite[Theorem~1.1(iv)]{Pickhardt} and \cite[Theorem~1.3]{Ozturk} and formalized by Leung \cite[\texttt{erdos\_1189.parts.iii}]{Leung}. \"Ozt\"urk \cite[Theorems~1.3, 1.4 and 1.9]{Ozturk} gave the upper coefficient $r$, a lower bound $1/2$ for the limit superior of $R(k)/\log k$, and values through $k=19$. Benyovszky \cite{Ben} gives the lower bound $R(k)\ge\tfrac12\log k-0.66$ for $k\ge5$. Theorem~\ref{main} attains the upper coefficient for all large sizes. In Section~\ref{sec:slack} we answer \"Ozt\"urk's question about the loss incurred by requiring irreducibility in a divisor bound.

Klein, Koukoulopoulos and Lemieux \cite[Theorem~2]{KKL} constructed a minimal covering system attaining $3\cdot2^{k-3}$. Van Doorn \cite{Doorn} gave the same moduli for the irreducible-set question and explained the role of the three remaining classes in his reply of 17 April 2026 (see also \cite[\S1.1]{Pickhardt}). In Theorem~\ref{classification} this is the choice $B=\{a-2,a-1\}$. The matching upper bound appears in \cite[Maximum modulus]{Snyder}, \cite[Theorem~1.1(ii)]{Pickhardt} and \cite[Theorem~1.2]{Ozturk}. We determine the entire equality class.
\begin{theorem}\label{max}
There are no covering sets of size less than five. For every $k\ge5$,
\[
 M(k)=3\cdot2^{k-3}.
\]
Exactly $2^{k-3}-k+2$ irreducible sets attain this value. They are the sets of Theorem~\ref{classification} with $p=3$ and $a=k-3$.
\end{theorem}
The same classification with $a=p-1$ gives Sun's solution of the divisor question \cite[Corollary~1.3]{Sun}.

\subsection{Counting with and without a cutoff}

When $j-1$ digits at a prime are available, a modulus can use any of $j$ prefix lengths. The next digit increases the logarithm of this number by $\ell_j=\log(1+1/j)$. Its cost in Simpson's inequality \cite[Corollary~2]{Simpson} is $p-1$. For each $p\ge5$ and $j\ge1$ take a segment of horizontal length $p-1$ and rise $\ell_j$. Starting at the origin concatenate the segments in decreasing order of slope, breaking ties arbitrarily. Only finitely many slopes exceed any positive threshold. Denote the height at $s$ by $G(s)$ and put
\[
      \A(k)=\int_0^kG(s)\,ds,\qquad \tau=\sum_{j\ge1}\ell_j^2.
\]
Thus $\A(k)$ is a finite sum of trapezoid areas, with the last segment truncated if necessary.

\begin{theorem}\label{area}
We have
\[
 \log I(k)=\A(k)+O(k\log k),\qquad
 \A(k)\sim\frac{4\sqrt{\tau}}3\frac{k^{3/2}}{\sqrt{\log k}} .
\]
\end{theorem}
Balister, Bollob\'as, Morris, Sahasrabudhe and Tiba \cite[Theorem~1.1 and \S\S5--6]{BBMST} obtained the leading term for minimal systems of classes. Their digit model, ordering of prime powers and constant $\tau$ underlie this calculation. Choosing one witness per set gives an upper bound immediately. In the other direction many assignments may give the same set, and deleting a modulus allows every other residue to change.

Snyder's written argument \cite[The count, and exactly what is conditional]{Snyder} and the frame construction in \cite[Theorem~1.1(i) and \S8]{Pickhardt} address this transfer. Snyder's finite reduction uses both a lower construction with a multiplicity bound and an upper estimate for displayed systems. Wijaya \cite[Theorem~1 and \S\S2--5]{Wijaya} gives an independent lower count by prime extensions and credits a direct upper estimate to \texttt{@gdyan2022}. We retain the actual prime locations in the main term. The error controls the logarithm and still allows a multiplicative factor $\exp(O(k\log k))$ in $I(k)$.

For a cutoff $x$ put
\[
           P_x(z)=\sum_{S\in\mathcal C([2,x]\cap\Z)}z^{|S|}.
\]
We shall prove in Section~\ref{sec:density} that $P_x(1)=2^{cx+o(x)}$ and give the exponential rate at each prescribed density in $(0,c)$. Even insisting on nearly the largest reciprocal sum leaves these rates unchanged.

The proofs separate at the point where we decide how many symbols to leave at a digit. Section~\ref{sec:area} leaves two and bounds how many moduli can still be chosen. Sections~\ref{sec:supply}--\ref{sec:adjust} arrange for a single symbol to remain in selected coordinates and show that every covering assignment must spend all the available congruences to achieve this.

A Lean 4 formalization of all 24 numbered results and of all four Formal Conjectures statements of Problem~\#1189, is available in \cite{OkechukwuLean}.

\section{Escaping a family of congruences}\label{sec:digits}

For $N=\lcm S$, write a residue modulo $N$ as a word with one coordinate for each $p^j\mid N$, $j\ge1$. The coordinate is the $j$th base-$p$ digit, starting with the units digit. The Chinese remainder theorem makes the coordinates independent. A congruence modulo $n\mid N$ prescribes the digits $p^j\mid n$. We call this set of digits its \emph{support} and the congruence a \emph{row}. A row hits a word when the prescribed symbols all agree with it.

We allow arbitrary finite supports and labelled rows, so that two rows can have the same support. A word escapes a list if no row hits it. An empty support hits every word. Irreducibility of a list of supports has the same quantifiers as for a set of moduli. For a fixed prescription, avoidance of a row is a clause requiring at least one discrepancy. The local inequality below is the geometric form of Simpson's theorem in \cite[Theorem~A.1]{BBMST}, taking the complement of $U$ among the used digits. In clause terminology it expresses positive surplus \cite[Lemma~1.11.1]{Kullmann}. The equality case also follows from \cite[Corollary~1.9.10 and Lemma~2.5.4]{Kullmann}. Indeed the projected clauses are unsatisfiable, every further nonempty projection has positive surplus, and at deficiency one some variable occurs exactly once with each sign. Benyovszky \cite{Ben} uses digit matching for covering systems. We give the matching argument because it will let us leave two symbols free in Section~\ref{sec:area}. In the contraction step, related to \cite[Theorem~2.5.5]{Kullmann}, the symbols may be prescribed anew on any sublist.

\begin{lemma}\label{local}
In an irreducible list, let $N(U)$ be the rows meeting a nonempty set $U$ of used digits, with alphabet sizes $p_i$. Then
\begin{equation}\label{hall}
             |N(U)|\ge 1+d(U),\qquad d(U)=\sum_{i\in U}(p_i-1).
\end{equation}
Every inclusion-minimal nonempty set attaining equality is a singleton.
\end{lemma}
\begin{proof}
Fix a covering assignment. The rows disjoint from $U$ form a proper sublist, so some outside word escapes them. On that word the compatible rows must cover $U$. In particular the projections of all incident rows cover $U$.

If \eqref{hall} fails, choose a minimal failing $U$. Give digit $i$ exactly $p_i-1$ copies. The rows whose nonempty trace on $U$ lies in $V\subseteq U$ number
\[
                 |N(U)|-|N(U\setminus V)|\le d(V).
\]
For $V=U$ this is the failure assumption, and otherwise it follows by minimality. Hall's theorem \cite{Hall} matches every incident row to a copy in its trace. At each digit choose a symbol avoiding all the rows matched there. This escapes the projections.

Now suppose a minimal equality set $U$ has at least two digits. Fix two rows $a,b$ at the same digit $i\in U$. Omit $a$ and match all digit copies to the remaining rows, requiring one copy of $i$ to go to $b$. Indeed, after removing this copy and both rows, each proper nonempty subset $V$ of digits still has at least $d(V)$ neighbours, while the whole set has $d(U)-1$. These bounds imply Hall's condition for any subset of the remaining copies.

Avoiding the matched rows forces $a$ to hit, since the projections cover. Thus $a$ and $b$ prescribe different symbols at $i$. This holds for every pair, so at most $p_i$ rows use $i$. Applying \eqref{hall} to $\{i\}$ gives equality there, a contradiction.
\end{proof}

For all digits together we recover Simpson's bound
\begin{equation}\label{simpson}
                      F(\lcm S)\le |S|-1 .
\end{equation}
Simpson's result already holds under minimality of the displayed classes.

\begin{lemma}\label{contract}
If exactly $p$ rows inspect a digit of alphabet size $p$, replace them by a single row on the union of their supports with that digit removed. The original list is irreducible if and only if the resulting list is irreducible.
\end{lemma}
\begin{proof}
Fix any selection of the other rows. If they cover by themselves, the block is dispensable in either list. Otherwise, on every word escaping them, all $p$ symbols must be covered. A proper part of the block cannot do this. In a cover using the whole block, the $p$ rows prescribe distinct symbols there and all agree with every escaping word elsewhere. Their remaining prescriptions therefore agree on overlaps and define the union row. Conversely, restrict the union prescription to the respective supports and give the rows distinct symbols at the deleted digit. These implications apply to every selection and every new assignment.
\end{proof}

The following way of adding digits will be used both to count sets and to turn repeated supports into distinct moduli. The case of successive prime extensions with the entire final period as the last row occurs in \cite[\S2]{Wijaya}.

\begin{lemma}\label{extend}
Start with an irreducible list on some digits, called the terminal list. Order a disjoint set of auxiliary digits. At each auxiliary digit of size $p$ add $p-1$ rows inspecting it and any earlier auxiliary digits. Allow terminal rows also to inspect auxiliary digits. Suppose every auxiliary digit is inspected by a terminal row or by a row ending at a later digit from which such a chain reaches a terminal row. The enlarged list is irreducible.
\end{lemma}
\begin{proof}
Assign the nonzero symbols at each last digit bijectively to its rows and use zero on their earlier digits. The first nonzero digit is caught. On the all-zero word the terminal cover works if all its extra prescriptions are zero.

Conversely, fix a covering sublist with arbitrary prescriptions. Every prefix escaping the auxiliary rows so far extends to an escaping auxiliary word, since at most $p-1$ symbols are excluded at the next digit. On each such word all terminal rows must be present and compatible, by irreducibility of the terminal list. Hence every auxiliary digit they inspect is constant on the escaping words.

If a digit is constant there, then at every escaping prefix all but one of its symbols must be excluded, since each survivor extends. All its rows must be present and compatible with every such prefix. Their earlier digits are therefore constant too. Working backwards along the chains forces every row.
\end{proof}

\section{Equality and exact enumeration}

\subsection{Two prime factors}

Let $S$ be an irreducible $k$-set and $N=\lcm S$. If $N$ is a power of two, the sum of the reciprocals of its distinct divisors above one is less than one, so they cannot cover. Otherwise
\begin{equation}\label{prod}
  \max S\le N=2^{F(N)}\prod_{p^j\mid N,\ j\ge1}\frac{p}{2^{p-1}}
                   \le 3\cdot2^{k-3}.
\end{equation}
Indeed the factor at 2 is one, the factor at 3 is $3/4$, and the factors decrease thereafter. Equality requires $N=3\cdot2^{k-3}\in S$. This singles out the following more general family.

\begin{theorem}\label{classification}
Let $p$ be an odd prime and $a\ge1$. The irreducible sets of $a+p$ divisors greater than one of $2^ap$ containing $2^ap$ are in bijection with the subsets
\[
               B=\{b_1<\dots<b_s\}\subseteq\{0,\ldots,a-1\},
               \qquad s\ge p-1.
\]
Take the mixed moduli $2^jp$ for $j\in B\cup\{a\}$ and the pure moduli $2^j$ for $1\le j\le a$ except at $b_p,\ldots,b_s$.
\end{theorem}
\begin{proof}
Call $j$ the height of either kind of modulus. The full set of digits attains equality in \eqref{hall}. Mark the top mixed row. At each step the marked row has the current top height and all other rows are original rows.

While more than $p$ mixed rows remain, the $p$-digit cannot be a singleton attaining equality. Lemma~\ref{local} gives a binary digit of degree two. The highest binary digit then has degree two as well, since its incident rows are a subset and its degree is at least two. Contract the marked row and its companion by Lemma~\ref{contract}. Their union after erasing the last digit is the mixed row one level lower. Mark it, retaining any other copy at that height. Both the number of rows and $F$ decrease by one. The number of mixed rows decreases by one precisely when the companion was mixed.

At the first height $j$ with $p$ mixed rows there are $j+p$ rows, so all $j$ pure rows remain. The $p-1$ unmarked mixed rows are the lowest original ones, since every mixed companion removed was the highest then unmarked. Thus above $j$ a pure row was absent exactly where a mixed companion was removed. This gives the stated rule.

Conversely the rule gives exactly one companion at every level down to and including the last mixed companion, if any. Once $p$ mixed rows remain, contracting them gives a row on the entire remaining binary prefix. Paired with the top pure row it contracts again, and successive pairs leave one empty row. Reversing the contractions proves irreducibility.
\end{proof}

For example, $p=3$, $a=4$ and $B=\{0,2,3\}$ give pure moduli $2,4,16$ and mixed moduli $3,12,24,48$. Contracting 16 and 48 gives another 24. The two copies of 24 give another 12. Now $3,12,12$ contract to 4, leaving $2,4,4$. This explains why the intervening lists need labels.

\begin{proof}[Proof of Theorem~\ref{max}]
Every covering set contains an irreducible one. If the latter has size at most four, its lcm has $F(N)\le3$. The only possibilities are $1,2,3,4,6,8$, each with fewer than $F(N)+1$ divisors above one. For $k\ge5$ apply Theorem~\ref{classification} with $a=k-3$ and $p=3$. The number of choices is $2^a-a-1>0$, and \eqref{prod} shows that they exhaust equality.
\end{proof}

Taking $a=p-1$ forces $B=\{0,\dots,p-2\}$. No pure modulus is omitted. Thus for every odd prime $p$ the divisors greater than one of $2^{p-1}p$ form an irreducible set, as proved by Sun \cite[Corollary~1.3]{Sun}.

\subsection{Remembering choices across fibres}

A digit can have more incident rows than there are symbols. We can still eliminate it if we remember which earlier choices work together. For a finite labelled list $V$ give each row a Boolean variable $z_n$ indicating its availability. For one fixed assignment on the digits already processed, let $f$ be true on a sublist when its projected rows cover all words on these digits. This is a monotone function. There may be many such functions, one for each choice of the earlier symbols.

Start with the single function $\bigvee_{n\in V}z_n$, since there is one word on no digits. Write $f|_A$ for the function obtained by setting variables outside $A$ to false. At a digit of size $p$ inspected by $T\subseteq V$, replace each function by all the functions
\begin{equation}\label{rec}
              \bigwedge_{j=1}^p f|_{(V\setminus T)\cup T_j},
              \qquad T=T_1\sqcup\cdots\sqcup T_p .
\end{equation}
The parts are labelled and may be empty. Retain only pointwise maximal functions after each digit. At the end take the disjunction of the retained functions and return its minimal true sets.

\begin{proof}[Proof of Theorem~\ref{exact}]
On the fibre with symbol $j$ the available rows are restricted to the rows not inspecting the digit and those prescribing $j$. The same earlier assignment must work on every fibre. This gives the conjunction in \eqref{rec}, and each partition is realized by assigning the corresponding symbols. Taking a disjunction over earlier assignments inside the conjunction could give different prescriptions to the same row on different fibres.

For any fixed partition the operation preserves pointwise domination. Hence every continuation of a discarded function is dominated by a continuation of a retained one. The final disjunction tests existence of an assignment on the chosen sublist. Its minimal true sets are precisely the irreducible sublists.

For an explicit implementation, represent a monotone function by the antichain of its minimal true sets. Restriction drops terms not contained in the allowed set. Disjunction takes the union of the two families and conjunction takes all unions of one term from each. In both cases remove strict supersets. Keeping a predecessor function and partition for each retained function recovers a witness by tracing a successful function back to the start. All these lists are finite and each digit is processed once.

Since $n\le2^{F(n)}$, the list $V_k$ is finite. By \eqref{simpson} and monotonicity of $F$ under divisibility it contains every modulus of every irreducible $k$-set. Theorem~\ref{max} guarantees at least one term for $k\ge5$. Reading the exponents and the sum of coefficients gives the four formulas.
\end{proof}

A set remains irreducible when the ambient cutoff grows. Thus with $P_0=P_1=0$ we also have
\[
 I(k)=[z^k]P_{M(k)}(z),\qquad
 m(k)=\#\{0\le x<M(k):x\in\Z,\ [z^k]P_x(z)=0\}.
\]
It is the coefficient at the specified size that matters here.

\section{Counting the choices of earlier digits}\label{sec:area}

We first explain why an area occurs in Theorem~\ref{area}. If each new digit cost $p-1$ rows, and each of those rows could use only earlier digits besides its own, the logarithm of the number of choices at cost $s$ would be bounded by $G(s)$, apart from the primes 2 and 3. Indeed $e$ digits at a prime give $e+1$ prefix lengths, and
$\sum_{j=1}^e\ell_j=\log(e+1)$. Even if we allow fractions of digits, moving cost from lower to higher slopes can only increase the rise. The maximizing order respects the order at each prime.

The difficulty is that an arbitrary irreducible set need have no such ordering. We shall find whole groups of digits at once. A row may inspect several digits of its own group. We bound the number of choices by comparing it with the height at \emph{every} point of the corresponding interval, then averaging.

\subsection{Finding groups}

Record all used digits. There are at most $k-1$ by \eqref{simpson}, and their primes and indices are at most $k$. The exponents at 2 and 3 can be specified separately in each row at logarithmic cost $O(\log k)$. Among the other digits let $U$ be those still to be processed. Put
\[
                          L=\lceil\log_2(2k)\rceil.
\]
Call a row short if its trace on $U$ has between one and $L$ digits.

\begin{lemma}\label{groups}
For nonempty $U$ there is a nonempty $V\subseteq U$ such that more than
$m=\sum_{i\in V}(p_i-2)$ short rows have their entire trace on $U$ in $V$.
\end{lemma}
\begin{proof}
Try to match the short rows to $p_i-2$ copies of each digit in their trace. If successful, avoiding the matched rows leaves at least two symbols at each digit. Choose independently and uniformly from the survivors. A longer trace hits with probability at most $2^{-L}$, so the probability of any such hit is at most $1/2$. This contradicts coverage by the projections on $U$ proved in Lemma~\ref{local}. A deficient family in Hall's theorem gives the assertion with $V$ its neighbourhood.
\end{proof}

Record $m$ of these rows and remove $V$ from $U$. None of the recorded rows meets the new $U$. Thus when $s$ rows have been recorded, the processed digits at primes at least five have total cost $s$ at costs $p_i-2$.

\subsection{Counting a group}

\begin{lemma}\label{pack}
Fix the digit list and the processed digits, and fix $U,V,s,m$ as above. Let $D_0$ count possible moduli on this list with nonempty trace of size at most $L$ on $U$ contained in $V$. For each $0<t\le1$,
\[
             \log D_0\le G(s+tm)+O\bigl(\log k+L\log(2/t)\bigr)
\]
with an absolute implied constant.
\end{lemma}
\begin{proof}
At costs $p_i-2$, place each digit of $V$ costing more than $tm/L$ in a group by itself. There are at most $L/t$ such digits. In a fixed order pack the remaining digits successively into groups of cost at most $tm/L$, starting a new group when the next digit will not fit. Each adjacent pair of these groups costs more than $tm/L$ together, so there are at most $2L/t+1$ of them.

A row names at most $L$ groups. For $n=\lceil4L/t\rceil$ the number of such choices is at most
\[
             \sum_{j=0}^L\binom nj\le (L+1)(en/L)^L .
\]
Membership in the named expensive singletons costs at most another $L$ bits. The other named groups have combined cost at most $tm$.

Consider now the processed digits together with all digits of the named inexpensive groups. If $e_p$ of these are at $p$, the intersection of a prefix with them has at most $e_p+1$ possibilities, even when they are scattered. The cost constraint is
$\sum_{p\ge5}e_p(p-2)\le s+tm$. To compare with $G$, let $g$ interpolate $\log(1+j)$ linearly at integers $j\ge0$. On $(j-1,j)$ its slope is $\ell_j\le1/j\le1/u$ at the point $u$. Thus for $e_p>0$,
\[
 g(e_p)-g\left(e_p\frac{p-2}{p-1}\right)
       \le\log\frac{p-1}{p-2}\le\frac1{p-2}.
\]
The fractional prefixes on the left at the reduced lengths now cost at most $s+tm$ at the original costs $p-1$. Their total rise is bounded by $G(s+tm)$. The loss summed once per prime is $O(\log k)$. Including the binary and ternary choices gives the claim.
\end{proof}

The class counted by $D_0$ is fixed before $t$ is chosen. Integrating its logarithmic bound over $0<t<1$ gives
\[
             m\log D_0\le\int_s^{s+m}G(u)\,du+O(m\log k),
\]
since $\int_0^1\log(2/t)\,dt=1+\log 2$. We can specify the digit list, its ordered partition and a row ordering in $\exp(O(k\log k))$ ways. These data determine the group sizes $m$ and the row classes used above. After the last group the remaining $k-s$ rows each have log count at most $G(s)+O(\log k)$ by the same interpolation. Monotonicity bounds their total main term by $\int_s^kG$. Summing proves the upper estimate.

\subsection{Realizing the area}

We use the prime estimates of Rosser and Schoenfeld \cite[Theorems~1, 5--7]{RS} in the following forms, with $C_0$ constant:
\begin{align}
 \pi(X)&\sim X/\log X,\qquad
 \sum_{p\le X}(p-1)\sim X^2/(2\log X),\label{pnt}\\
 \sum_{p\le X}\frac1p&=\log\log X+C_0+O(1/\log X),\qquad
 \sum_{p\le X}\frac{\log p}p=\log X+O(1),\label{mert}\\
 \prod_{p\le X}(1-1/p)^{-1}&\ll\log X .\label{euler}
\end{align}
The second estimate in \eqref{pnt} follows by subtracting $\int_2^X\pi(u)\,du\sim X^2/(2\log X)$ from $(X-1)\pi(X)$.

For large $k$ begin with $b=\lceil\sqrt k\rceil$ binary and then $b$ ternary digits. Use one row $2^j$ at each binary digit and the pair $3^j,2\cdot3^j$ at each ternary digit. These $3b$ rows provide $(b+1)^2\ge k$ possible multipliers. Follow the segments of $G$ for the longest initial run of whole segments of total length at most $k-3b-2$. Use the balance on further binary digits with one pure row each. Finally add a new binary digit with two rows, one using its binary prefix alone and one using every digit. They are distinct and reduce to a terminal pair on one digit. The second row inspects every earlier digit, so Lemma~\ref{extend} applies.

At the start $s$ of the segment for $p^j$ choose $p-1$ distinct moduli $p^jd$ where $d$ uses earlier primes other than $p$. The number of multipliers is
\[
                       H_s=(b+1)^2 e^{G(s)}/j\ge k .
\]
Indeed the $j$ lengths at $p$ were counted in $e^{G(s)}$ and must be removed. Each modulus identifies its segment by its last digit in the fixed order. Thus the choices are independent and recoverable. As in the prime layers of \cite[\S\S2--3]{Wijaya}, we count subsets. Using $\binom Hm\ge(H/m)^m$ gives a contribution at least $(p-1)(G(s)-O(\log k))$ to the logarithm. Replacing left rectangles by trapezoids costs at most $k\log 2$.

For the omitted area, segments of slope above $1/\sqrt k$ contribute total rise at most $\sqrt k\sum_j\ell_j^2$, by counting all integers $p-1<\sqrt k\,\ell_j$. The remaining rise through $k$ is at most $\sqrt k$. If the first omitted segment is at $p$, every smaller prime at least five has already supplied its first digit. By \eqref{pnt}, $p=O(\sqrt{k\log k})$. The missing length including the initial and terminal costs is therefore $O(\sqrt{k\log k})$, giving missing area $O(k\sqrt{\log k})$. This proves the lower estimate.

\subsection{The leading constant}

Write $B(T),V(T)$ for length and rise through all slopes at least $1/T$. Then
\[
\begin{aligned}
 B(T)&=\sum_j\sum_{5\le p\le1+T\ell_j}(p-1)
                  \sim\frac{\tau T^2}{2\log T},\\
 V(T)&=\sum_j\ell_j\sum_{5\le p\le1+T\ell_j}1
                  \sim\frac{\tau T}{\log T}.
\end{aligned}
\]
For fixed $j$ these estimates term by term follow from \eqref{pnt}. Up to $j=\sqrt T$, the inequality $\ell_j\ge1/(j+1)$ makes $\log(1+T\ell_j)$ comparable with $\log T$, so the normalized summands are bounded by $O(\ell_j^2)$. Beyond $\sqrt T$ counting integers gives tails bounded by $O(T^2\sum_{j>\sqrt T}\ell_j^2)$ and $O(T\sum_{j>\sqrt T}\ell_j^2)$ respectively. Since the sum in each bound is $O(T^{-1/2})$, both tails are negligible.

At $T=(1\pm\eps)\sqrt{s\log s/\tau}$ the length is asymptotic to $(1\pm\eps)^2s$. Squeezing the rise and then letting $\eps$ decrease gives $G(s)\sim2\sqrt{\tau s/\log s}$. Integration gives the second assertion of Theorem~\ref{area}, since the derivative of $s^{3/2}/\sqrt{\log s}$ is asymptotic to $\tfrac32\sqrt{s/\log s}$.

\section{The available moduli}\label{sec:supply}

\subsection{Counting and weighing the same integers}

Let $U_x$ consist of integers in $[2,x]$ all of whose prime factors are at most $\sqrt x$. By \eqref{hall} applied to the first digit at $p$, every irreducible set under the cutoff lies in $U_x$. Write $H(u)=\sum_{1\le n\le u}1/n$.

\begin{lemma}\label{available}
We have
\[
 |U_x|=cx+O(x/\log x),\qquad w(U_x)=r\log x+O(1).
\]
Without a cutoff, $R(k)\le r\log k+O(\log\log k)$.
\end{lemma}
\begin{proof}
An integer at most $x$ has at most one prime factor above $\sqrt x$, counted with multiplicity. Hence
\[
\begin{aligned}
 |U_x|&=\lfloor x\rfloor-1-\sum_{\sqrt x<p\le x}\lfloor x/p\rfloor,\\
 w(U_x)&=H(x)-1-\sum_{\sqrt x<p\le x}\frac{H(x/p)}p .
\end{aligned}
\]
Removing floors costs at most $\pi(x)$. By \eqref{mert} the sum of $1/p$ on this interval is $\log 2+O(1/\log x)$ and that of $(\log p)/p$ is $\tfrac12\log x+O(1)$. Substitution of $H(x/p)=\log x-\log p+O(1)$ proves the first two assertions.

For the fixed-size upper bound compare \"Ozt\"urk \cite[Theorem~1.4]{Ozturk}. For a $k$-set, moduli above $k$ contribute at most one. Put $Y=\sqrt{k\log k}$. By \eqref{simpson},
\[
   \sum_{\substack{p\mid\lcm S\\p>Y}}\frac1p
       \le\frac{k}{Y(Y-1)} .
\]
Multiplying by $H(k)$ bounds the contribution from their multiples up to $k$ by $O(1)$. The interval $\sqrt k<p\le Y$ adds at most
$H(k)(\log(\log Y/\log\sqrt k)+O(1/\log k))=O(\log\log k)$.
\end{proof}

\subsection{Separating the primes from the multipliers}

To approach both bounds we need many moduli with the same large prime factors. We first describe the integers from which we shall choose. We shall then erase their small factors temporarily. This leaves repeated rows, which we shall force one by one before restoring the factors to distinguish the moduli.

Fix $0<\eps<c/2$. Choose positive constants in the order
\[
                  \eta,\ \alpha,\ \mu,\ \lambda,\ \delta ,
\]
with $\eta<1/20$ and each subsequent constant less than a tenth of its predecessor. We will take $\eta,\alpha$ and $\delta/\lambda$ sufficiently small in terms of $\eps$. Put
\[
 y=x^\delta,\quad L_0=\lcm(1,\ldots,\lfloor y\rfloor),\quad
 h=\lceil1/\delta\rceil,\qquad D=\lfloor x^\mu\rfloor .
\]
The primes used in the repeated rows lie in $(y,x^{1/2-\eta}]$. Call these primes small through $x^\alpha$ and large thereafter. The gap between $\lambda$ and $\mu$ will leave many more available symbols than repeated rows per choice of primes. The gap between $\mu$ and $\eta$ will pay for the congruences that select them.

Reserve finitely many disjoint intervals $(u/2,u]$ for auxiliary primes. Two of these lie inside
\[
 (x^{2\delta},x^{3\delta}],\qquad
 (x^{1/2-\eta/2},x^{1/2-\eta/3}]
\]
respectively, with $u$ a fixed power of $x$ strictly inside the indicated range. The others, specified in Section~\ref{sec:adjust}, also have $\log u\asymp\log x$. Their total prime reciprocal sum is $o(1)$ by \eqref{pnt}.

Partition the small and large ranges separately into intervals of endpoint ratio at most $1+\theta$, with $O_\theta(\log x)$ intervals, using a fixed $\theta>0$ chosen last. The unreserved primes in each interval form a bin. Discard bins with fewer than $x^{\delta/2}$ primes. In a bin $a$ with $m_a$ primes retain exactly
\[
                  n_a=l_a^h,\qquad l_a=\lfloor m_a^{1/h}\rfloor
\]
of them. This power will allow one prime to be specified by a word of length $h$. The discarded bins cost $O_\theta(x^{-\delta/2}\log x)$ in reciprocal sum. Rounding removes a proportion $O_h(m_a^{-1/h})$ in each remaining bin. Since the primes there are comparable and their total reciprocal sum over all bins is bounded by \eqref{mert}, this loss is $o(1)$ too. For the upper endpoint $u_a$ we have
\begin{equation}\label{bin}
               n_a\ll u_a/\log x,\qquad u_a\le(1+\theta)p
               \quad(p\text{ in bin }a).
\end{equation}

A \emph{type} $A$ is a set of retained bins including a large bin and satisfying $u(A)=\prod_{a\in A}u_a\le x$. Choose a tuple of one prime per bin of $A$ and multiply its product by any
\begin{equation}\label{multipliers}
                  d\mid L_0,\qquad d\le\min(x^\lambda,x/u(A)).
\end{equation}
Write $W_A$ for the number of choices of $d$. Unique factorization recovers both the tuple and the multiplier. Each type has at most $h$ bins, so there are $(\log x)^{O_h(1)}$ types. There are large bins for large $x$ by \eqref{mert} and the negligible losses. Any two distinct bins including a large one form a type, since their endpoints have product at most $x^{1-2\eta}$. Thus every bin occurs.

\begin{lemma}\label{supply}
The parameters can be chosen so that the integers just described number at least $(c-\eps/2)x$ and have reciprocal sum at least $(r-\eps/2)\log x$ for all sufficiently large $x$.
\end{lemma}
\begin{proof}
Measure losses from $U_x$ in units of $x$ for number and $\log x$ for weight. Discarding multiples of $d$ costs at most $(1+o(1))/d$ in either measure, uniformly by the bounds $x/d$ and $H(x)/d$.

Primes between $x^{1/2-\eta}$ and $\sqrt x$ cost $-\log(1-2\eta)+o(1)$ by \eqref{mert}. Squares above the small-factor range cost at most $(1+o(1))\sum_{p>y}p^{-2}=o(1)$. For two distinct primes in the same bin, sum the squares of the bin reciprocal sums. Their maximum is $O(1/\log x)$ by \eqref{bin} and their sum is bounded.

Integers with no prime above $x^\alpha$ cost $O(\alpha)+o(1)$. Indeed for counting we may first set aside the integers below $\sqrt x$. The sum of $\log n$ over the smooth integers in question is bounded by
\[
    \sum_{p\le x^\alpha}\sum_{j\ge1}\frac{x\log p}{p^j}
        =x\sum_{p\le x^\alpha}\frac{\log p}{p-1}
        =x(\alpha\log x+O(1)).
\]
Divide by $\tfrac12\log x$. For weight use \eqref{euler} at $x^\alpha$.

At each $p\le y$ discard multiples of the first power of $p$ above $y$. The cost is $O(\pi(y)/y)=o(1)$. The part of $n$ on primes through $y$ now divides $L_0$. Its logarithm is a sum of $\log p$ over prime powers dividing $n$. The same divisibility estimate bounds its normalized total in either measure by
$(1+o(1))\sum_{p\le y}(\log p)/(p-1)$. Hence the cost of this part exceeding $x^\lambda$ is at most $\delta/\lambda+o(1)$.

Finally discard $n>x/(1+\theta)^h$ to allow rounding each prime to its bin endpoint. The losses are at most $1-(1+\theta)^{-h}+o(1)$ and $o(1)$ respectively. Every remaining integer has the required form. First make the losses involving $\eta,\alpha,\delta/\lambda$ small, then choose $\theta$ with $h$ fixed. Lemma~\ref{available} gives the result.
\end{proof}

\section{Forcing a selected prime in each bin}\label{sec:tests}

Erase the multipliers. We wish to use $w_A$ rows per tuple of type $A$, for \emph{any} integers $1\le w_A\le W_A$. We call these the pattern rows. For now each prime stands for its first digit. We shall add rows on one or two primes so that the resulting list is irreducible.

\subsection{Why the last bin matters}

Consider two large bins, with one selected prime in each and one row for each of the types $\{1\},\{2\},\{1,2\}$. In the first test require the selected prime of bin 1 to take the value 1. Its singleton row catches it. In the second test allow 0 or 1 there, but require the selected prime of bin 2 to take 1 or 2. The value 1 in bin 2 is caught by its singleton row. The value 2 is caught by the joint row if the first value is zero, and otherwise the first singleton already hits. Thus the first row can be necessary in one test and leave a place for the joint row in another.

Number the large bins $1,\dots,b_*$ in increasing order, writing $\max A$ for the last large bin in $A$. Put
\[
                   W_j^*=\sum_{\max A=j}w_A .
\]
The singleton type exists, and the number of types and \eqref{multipliers} give
\begin{equation}\label{room}
                 1\le W_j^*\le x^{\lambda+o(1)}<D-1 .
\end{equation}
Assign different labels $1,\ldots,W_j^*$ to the pairs $(A,v)$ with $\max A=j$ and $1\le v\le w_A$. Use the same labels for every tuple. Its row indexed by $v$ prescribes this label at the last prime and zero at every other prime of the tuple.

In test $i$ select one prime per bin. The selected small primes must be zero. At the selected prime of a large bin $j<i$ allow zero and its $W_j^*$ labels, and at $i$ allow only its labels. The first selected large prime with nonzero symbol then determines a labelled type. Its row on the selected tuple hits, because all the earlier required symbols are zero.

\subsection{Implementing the tests}

Use distinct primes from the first reserved interval for a root $\rho$ and $h$ code coordinates $s_{a1},\ldots,s_{ah}$ per bin. Use distinct primes from the second for switches $t_i$, one per large bin. By \eqref{pnt} each interval supplies more than the required $O_{h,\theta}(\log x)$ primes. In particular $l_a\le x^{1/(2h)}<s_{av}$.

Put $d_p=1$ at a small prime and $d_p=D$ at a large prime. Split $p-d_p$ as evenly as possible into $h$ integers $c_{pv}$, so that $c_{pv}>p/(2h)$ for large $x$. The following table gives all rows besides the patterns. A pair of entries in the left column denotes a two-coordinate support.
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Support & Number of rows & Range\\
\midrule
$\rho$ & $\rho-b_*$ & \\
$s_{av}$ & $s_{av}-l_a$ & $1\le v\le h$\\
$\rho,t_i$ & $t_i-1$ & $1\le i\le b_*$\\
$s_{av},p$ & $c_{pv}$ & $p$ in bin $a$\\
$t_i,p$ & $D-W_j^*-\ind_{j<i}$ & $p$ in large bin $j\le i$\\
\bottomrule
\end{tabular}
\end{center}
Here $\ind_{j<i}$ is one for $j<i$ and zero otherwise. The last row of the table has positive multiplicity by \eqref{room}. For each $i$ its total over $p$ is bounded by
\begin{equation}\label{switch}
                   Dx^{1/2-\eta}<t_i/2
\end{equation}
because $\mu<\eta/2$.

\begin{proposition}\label{control}
For all sufficiently large $x$, the pattern rows and the rows in the table form an irreducible list for every allowed choice of the $w_A$.
\end{proposition}

For existence, use the one-coordinate rows to leave exactly $b_*$ root values and $l_a$ symbols at each code coordinate in bin $a$. Identify the root values with the tests. At root value $i$ the $t_i-1$ rows on $\rho,t_i$ exclude every nonzero symbol at $t_i$. Identify the $l_a^h$ codewords in bin $a$ bijectively with its primes. For prime $p$ partition the symbols outside $\{0,\ldots,d_p-1\}$ into blocks of sizes $c_{pv}$. Exclude block $v$ when $s_{av}$ agrees with position $v$ of the word for $p$. At the selected prime all blocks are excluded. When $t_i=0$, at every prime of each large bin $j\le i$ exclude from $\{0,\ldots,D-1\}$ exactly the symbols outside the alphabet prescribed in test $i$. This uses the last line of the table and does not require knowing which prime the code selects. Every word escaping the table now hits a pattern by the first nonzero symbol argument.

The converse will use the same tests without assuming that any prescriptions have survived. Two facts allow us to recognize them. The code rows can greatly reduce the alphabet at a prime for at most one word. Also, a prime which still has many symbols can be left until the end of the avoidance argument.

\subsection{Surviving codewords}

Fix for the rest of this section and the next a covering sublist with arbitrary new prescriptions. All original rows, including repeated copies, retain their identities. A surviving codeword avoids the one-coordinate code rows. At such a word call $p$ \emph{restricted} if fewer than $p/(4h)$ symbols survive its code rows, before any switch rows are applied.

\begin{lemma}\label{bijection}
In each bin either there is a surviving word restricting no prime or the surviving words correspond bijectively to the primes they restrict.
\end{lemma}
\begin{proof}
At least $l_a$ symbols survive at each position, giving at least $n_a$ words. If two words differ at $v$, each row in block $v$ is applicable to at most one of them. The sum of the numbers of excluded symbols at $p$ is at most
\[
                 2(p-d_p)-c_{pv}<2p-p/(2h).
\]
Thus $p$ cannot be restricted at both words. If every word restricts at least one prime, the $n_a$ primes must account for at least $n_a$ words. Equality forces the bijection.
\end{proof}

Whenever possible choose one word restricting no prime. Otherwise we may choose which prime to restrict. In the large bins we shall consider all choices allowed by this rule. In the small bins make the choices independently, using the uniform distribution in the bijective case.

At a small prime in a bijective bin reserve its sole surviving symbol at its restricting word if there is only one, and two surviving symbols otherwise. There is always a survivor since the code rows number $p-1$. In bins where we chose a word restricting nothing, reserve no symbols. Conditional on the codes, draw the small prime symbols independently, uniformly among the reservations when restricted and uniformly among survivors outside the reservations otherwise.

\begin{lemma}\label{reserve}
For each prescribed symbol at a small prime in bin $a$, the probability of agreement is at most $1/n_a$. It is at most $1/(2n_a)$ unless the symbol is the sole reservation of its prime.
\end{lemma}
\begin{proof}
An unreserved symbol has conditional probability at most $1/(p/(4h)-2)\le8h/p\le1/(2n_a)$ by \eqref{bin} for large $x$. A reserved symbol can occur only at its restricting codeword, of probability $1/n_a$. If there are two reservations its conditional probability there is $1/2$.
\end{proof}

\section{Necessity under arbitrary reassignment}\label{sec:necessity}

A surviving root value avoids the one-coordinate root rows. At such a value call switch $i$ active if the rows on $\rho,t_i$ leave fewer than $t_i/2$ possible symbols. A switch can be active at most once, since at two root values its $t_i-1$ rows together cannot exclude more than $t_i-1$ symbols counted across the two values.

We shall first show that each surviving root value needs an active switch. We can then examine one switch at a time. At test $i$ we will avoid all patterns ending earlier and compare the chance of a hit at $i$ with the number of rows available there.

\subsection{Extending a partial escape}

Consider a root value with no active switch, or with exactly one active switch $i$. In the latter case fix any surviving symbol of $t_i$ and apply its rows on $t_i,p$. At the restricted primes of bins $j\le i$ fix any remaining symbols. With no active switch fix no large primes. Call the other large primes free. A fully fixed pattern is one all of whose primes have been assigned symbols.

\begin{lemma}\label{free}
Outside an event of probability less than $x^{-4}$ depending only on the small codes and small prime symbols, the following holds for every choice just described, including all allowed large codewords. If no fully fixed pattern hits, the partial word extends to an escape.
\end{lemma}
\begin{proof}
For each set $J$ of actual large primes occurring as the large part of a pattern, let $N_J$ count retained patterns with that large part agreeing with all their small prime symbols. This count precedes any choices at large primes. We first show for every fixed positive integer $m_0$ that
\begin{equation}\label{moment}
                        \E N_J^{m_0}\le x^{m_0\lambda+o(1)} .
\end{equation}
Condition on the small codes. In expanding the moment choose $m_0$ types in $(\log x)^{O_h(m_0)}$ ways. There are at most $hm_0$ small positions. Mark those occupied by the restricted prime of their bin, if it exists. Partition the others according to equality of primes. The number of markings and partitions depends only on $h,m_0$. For each distinct unrestricted prime, inconsistent prescriptions give probability zero, and consistent ones cost at most $8h/p$ \emph{once}, however many times the prime occurs. Conditional independence across primes now bounds the sum over these choices by
\[
             \left(1+\sum_{y<p\le x^\alpha}8h/p\right)^{hm_0}=O(1)
\]
by \eqref{mert}, with parameters fixed. Restricted positions have at most one prime choice. The row indices contribute at most $x^{m_0\lambda}$. This proves \eqref{moment} uniformly in the codes.

There are at most $x$ different $J$, since their products are distinct integers at most $x$. Choose $m_0$ so that $m_0(\mu/2-\lambda)>6$. Markov's inequality bounds the probability that some $N_J>x^{\mu/2}$ by
\[
                 x^{1-m_0(\mu/2-\lambda)+o(1)}<x^{-4}.
\]
We use this one exceptional event for all subsequent choices.

For a draw outside it, erase the fixed coordinates of compatible patterns and discard incompatible patterns. No empty pattern remains by hypothesis. Let $L_p$ count the available symbols at a free prime. An unrestricted prime has at least $p/(4h)-D\ge p/(8h)$, since $p>x^\alpha$. Each of the at most $b_*$ free restricted primes has at least $D$ since it is outside the active test. Consequently
\[
        \max_p 2/L_p=O(x^{-\mu}),\qquad
        \sum_p2/L_p\le 2b_*/D+\sum_{x^\alpha<p\le\sqrt x}16h/p=O(1).
\]
If there are no free primes there are no remaining patterns. Otherwise, for every free prime $p$, summing over remaining supports $E$ with multiplicity gives
\begin{equation}\label{avoid}
 \sum_{E\ni p}\prod_{q\in E}\frac2{L_q}
 \le (1+b_*)^h x^{\mu/2}\frac2{L_p}
          \prod_{\substack{q\ {\rm free}\\q\ne p}}(1+2/L_q)<1 .
\end{equation}
Indeed at most $h$ fixed large primes can be restored from at most $b_*$ choices, after which the multiplicity is at most $N_J$. The product is bounded and $b_*=O_\theta(\log x)$.

We use the counting induction of Rosenfeld \cite{Rosenfeld} in the hypergraph form of Wanless and Wood \cite[Lemma~4]{WW}. We vary the factor by prime as in their graph argument \cite[proof of Theorem~15]{WW}. Let $Z(B)$ count words on a set $B$ of free primes avoiding all remaining patterns supported inside $B$. We claim
\[
               Z(B)\ge (L_p/2)Z(B\setminus\{p\})\qquad(p\in B).
\]
Start with $Z(\varnothing)=1$. Of the $L_pZ(B\setminus\{p\})$ extensions, a particular pattern on $E\subseteq B$ containing $p$ spoils at most $Z(B\setminus E)$, since its symbols on $E$ are prescribed. Applying the inductive inequalities while removing $E\setminus\{p\}$ shows that the fraction spoiled is at most
\[
                  \frac1{L_p}\prod_{q\in E\setminus\{p\}}\frac2{L_q}.
\]
By \eqref{avoid} the total fraction is less than half. This proves the claim and gives a choice avoiding all patterns. Each inactive switch has at least half its alphabet left after the root rows, so \eqref{switch} lets us avoid its other rows last.
\end{proof}

With no active switch every pattern has a free large prime. Lemma~\ref{free} would give an escape. There are at least $b_*$ surviving root values and at most $b_*$ activations in all. Hence exactly $b_*$ values survive, each activating a different switch, and all one-coordinate root rows are present.

\subsection{Forcing the labels in order}

\begin{lemma}\label{slots}
Every pattern row is present. At each of its small primes it prescribes the sole reserved symbol. Every large bin has the bijection of Lemma~\ref{bijection}.
\end{lemma}
\begin{proof}
Induct on the last large bin $i$ of a pattern. Fix the root value activating $i$, any surviving symbol at $t_i$ and any allowed large codes. A restricted prime in bin $j\le i$ has at least
\begin{equation}\label{spare}
                   W_j^*+\ind_{j<i}
\end{equation}
symbols remaining, since the code rows leave at least $D$ before the switch.

Draw the small codes and symbols as in Lemma~\ref{reserve}. In order through $j<i$, leave bins without a restricted prime free. At a restricted prime choose uniformly among the remaining symbols avoiding all patterns ending there whose other primes are fixed and agree. At most $W_j^*$ symbols are forbidden. Indeed, for each label ending at $j$, every large prime of a fully fixed tuple is determined by the large codes. By induction each required small symbol is the sole reservation of its prime. It occurs only at its restricting codeword, so the draw identifies at most one small prime per required bin. Thus at most one tuple per label can contribute, for every draw. The extra symbol in \eqref{spare} ensures a choice. At $i=1$ there are no earlier steps.

If bin $i$ has no restricted prime, no fully fixed pattern can now hit and Lemma~\ref{free} contradicts coverage. Thus this bin has a bijection. Choose the symbol at its restricted prime independently and uniformly from its $a_i\ge W_i^*$ survivors. Outside the exceptional event some fully fixed pattern ending at $i$ must hit. We bound this probability on the original probability space, without conditioning on avoiding the exceptional event.

For a type $A$ ending at $i$ there is at most one fully fixed large tuple. Write $A_{\rm s}$ for its small bins and $n(A_{\rm s})=\prod_{a\in A_{\rm s}}n_a$. For each of the $n(A_{\rm s})$ small tuples the probability of matching its prescriptions is at most $1/n(A_{\rm s})$ by independence across bins. Dropping all earlier large requirements and using independence at $i$ gives
\begin{equation}\label{hit}
 1-x^{-4}\le\Pr(\text{a fully fixed hit at }i)
       \le\sum_{\max A=i}\frac{w_A}{a_i}
       =\frac{W_i^*}{a_i}\le1 .
\end{equation}
An extra survivor would lose at least $1/a_i>x^{-4}$. Thus $a_i=W_i^*$. A missing row on the selected large tuple loses its full allowance in the union bound. A prescription at a small prime other than a sole reservation loses at least half by Lemma~\ref{reserve}. In either case the deficit is at least
\[
                 \frac1{2a_i n(A_{\rm s})}\ge\frac1{2x^2}>x^{-4},
\]
since $n(A_{\rm s})\le u(A)\le x$. All earlier large bins have bijections by induction. Varying the large words independently therefore tests every large tuple. This proves the assertions for $i$ and closes the induction.
\end{proof}

\begin{proof}[Completion of the proof of Proposition~\ref{control}]
We still need to force the rows that imposed the tests. Fix test $i$ and any of the choices used in Lemma~\ref{slots}. In bin $j<i$ suppose there were more than $W_j^*+1$ survivors before the greedy choice. On every history up to this choice at least two alternatives would remain. A particular row of the pair type $\{j,i\}$ on the selected primes would then have probability at most $1/2$ of matching at $j$. Since the draw at $i$ is independent, this row contributes at most $1/(2a_i)$ instead of $1/a_i$ in \eqref{hit}. The deficit is impossible.

Thus \eqref{spare} is exact for all $j\le i$. At each selected prime the two reductions
\[
                  p\longrightarrow D\longrightarrow W_j^*+\ind_{j<i}
\]
must each use every available row, with distinct effective exclusions. Varying the codewords forces all large code rows and all switch--prime rows. This holds for every surviving symbol at $t_i$. A positive block of switch--prime rows cannot all apply at two different symbols. Hence exactly one survives and all $t_i-1$ root--switch rows are necessary.

Every small prime occurs in a tuple with a large prime. By Lemma~\ref{slots} it has a sole reservation, so its bin has a bijection and its code rows must exclude $p-1$ symbols at its restricting word. All are necessary. Finally each bin has exactly $l_a^h$ surviving words with at least $l_a$ choices in each position. Equality forces all one-coordinate code rows. This accounts for the whole table.
\end{proof}

\section{Distinct moduli at every size}\label{sec:adjust}

The repetitions in Proposition~\ref{control} serve two purposes. They let us choose many different multipliers for one tuple, and they let us change the size in large steps. Auxiliary digits will distinguish the repeated rows and supply the smaller steps between successive sizes. Compare the multiplier and subset-sum arguments of \cite[Lemmas~5.1, 5.2 and 6.1]{Pickhardt}. Here every product must also stay below $x$.

\subsection{Enough distinct multipliers}

\begin{lemma}\label{divisors}
There are $\gg_\delta\sqrt x$ divisors of $L_0$ at most $\sqrt x$.
\end{lemma}
\begin{proof}
Choose a fixed large integer $j$ and $0<a<b'<\delta/2$ so that
\[
                    1/2-\delta/2<ja<jb'<1/2.
\]
Let $P$ range over products of $j$ distinct primes in $(x^a,x^{b'}]$. For $v\le\sqrt x/P$ we have $v\le x^{\delta/2}$. Even if a prime divides both $v$ and $P$, its full power in $Pv$ is at most $x^{b'+\delta/2}<y$. Thus $Pv\mid L_0$. Any such integer has at most $1/(2a)$ prime factors above $x^a$, so its number of representations is bounded in terms of $a,j$.

By \eqref{mert} the reciprocal sum over the prime interval tends to $\log(b'/a)>0$. In its $j$th power the repeated terms cost $O_j(\sum_{n>x^a}n^{-2})=o(1)$ with the interval fixed. Hence $\sum_P1/P\gg1$. The number of pairs is $\sum_P\lfloor\sqrt x/P\rfloor\gg\sqrt x$.
\end{proof}

For every pattern tuple choose any $w_A$ different multipliers allowed by \eqref{multipliers}. All control supports other than $t_i,p$ have product at most $\sqrt x$. Indeed the two possible large products are bounded by $x^{3\delta+1/2-\eta/3}$ and $x^{3\delta+1/2-\eta}$, and $3\delta<\eta/3$. Each support has multiplicity $o(\sqrt x)$, so Lemma~\ref{divisors} suffices. For $t_i,p$ we need at most $D$ distinct divisors through $x^{2\mu}$. Products of $j$ distinct primes up to $x^{3\mu/(2j)}$ for fixed $j>3\mu/(2\delta)$ divide $L_0$ and give $x^{3\mu/2+o(1)}$ choices by \eqref{pnt}. The resulting moduli are at most $x^{1-4\eta/3+2\mu}<x$.

\subsection{Making the auxiliary digits necessary}

Use the digits of $L_0$ in increasing order of prime and then exponent. Allow in addition the first few further binary digits, up to a fixed number $J_0$, and optionally one further digit at each odd prime $q\le y$. At $q^j$ use the $q-1$ moduli
\[
                           q^jd,\qquad 1\le d<q .
\]
Every prime power of $d$ is already available. These moduli are $O_{J_0}(y^3)$, since the extra power increases the maximal power by at most $q$ for odd $q$ and by at most $2^{J_0}$ for 2. Use each maximal power as the multiplier of a different one-coordinate root row. This is possible since $\rho-b_*\gg y$ and all these powers are below $\sqrt x$. All earlier digits at the same prime are thereby inspected.

We also allow optional primes in the remaining reserved intervals. Choose a finite increasing sequence of exponents
\[
 \delta<d_1<2\delta,\qquad d_i<d_{i+1}<2d_i,\qquad
                       1/4<d_{\rm last}<1/2 .
\]
For example increase by a factor $3/2$ until passing $1/4$, perturbing within the strict inequalities to avoid the two control exponents. Take intervals $(u/2,u]$ for $u=x^{d_i}$ and a final interval with $u=\sqrt{x/\log x}$. For large $x$ they are disjoint. Their primes were excluded from all the bins.

In increasing order at each chosen prime $\ell$ use $\ell-1$ distinct multipliers from Lemma~\ref{divisors}. There are enough since $\ell=o(\sqrt x)$. After the first chosen prime replace one multiplier by the preceding chosen prime. This exceeds $y$ and cannot duplicate a divisor of $L_0$. Use the last chosen prime, if any, as multiplier on one more root row. Fill the other root rows with distinct available multipliers. The optional moduli are at most $\sqrt{x/\log x}\sqrt x$, and the root products are at most $x^{3\delta}\sqrt x<x$.

Each auxiliary modulus is identified by its last auxiliary digit and its multiplier. Each remaining modulus has a nonauxiliary part which identifies its support. Thus all moduli are different. Every auxiliary digit leads by later inspections to a root row. Lemma~\ref{extend} and Proposition~\ref{control} prove irreducibility for every permitted choice.

\begin{lemma}\label{adjust}
For a constant $\kappa>0$ depending only on the fixed parameters, the optional digits can increase the size by any integer from zero through $\kappa x/\log^2 x$.
\end{lemma}
\begin{proof}
If the available sums include $[0,U]\cap\Z$, adding an optional cost $w\le U+1$ extends the interval through $U+w$. Binary extras give $[0,J_0]\cap\Z$. For large odd primes $q$ the sum of $p-1$ over preceding odd primes exceeds $q$ by \eqref{pnt}. Choose $J_0$ to handle the finitely many exceptions. The interval now reaches $\gg y^2/\log y$.

The first reserved optional endpoint is smaller than this for large $x$. Each band contributes $\gg u^2/\log u$ by \eqref{pnt}, exceeding the next endpoint because $d_{i+1}<2d_i$, and finally because $2d_{\rm last}>1/2$. The last band contributes $\gg x/\log^2 x$. Changing the root multipliers uses no extra rows.
\end{proof}

\subsection{Keeping the harmonic mass}

Before adding optional digits the number of nonpattern rows is uniformly
\begin{equation}\label{overhead}
 O(y^2+x^{1-2\eta})+
 x^{o(1)}\bigl(x^{3\delta}+x^{1/2-\eta/3}+Dx^{1/2-\eta}\bigr)=o(x).
\end{equation}
Indeed the base digits cost at most $\sum_{q\le y}q\lfloor\log y/\log q\rfloor=O(y^2)$ by \eqref{pnt} or by separating first and higher powers. The code--prime pairs cost at most $\sum_{p\le x^{1/2-\eta}}p$. The three remaining terms count the unary rows, root--switch rows and switch--prime rows, with logarithmically many bins and switches.

Let $N_0$ be the number of actual tuples. Their products are distinct and have no prime factor at most $y$. For any fixed $K\le y$, inclusion-exclusion gives
\[
              N_0\le x\prod_{p\le K}(1-1/p)+O_K(1).
\]
Letting first $x$ and then $K$ tend to infinity gives $N_0=o(x)$ by \eqref{mert}.

At each tuple insist on the multiplier 1 and every allowed multiplier
\[
                         d\le\frac{x}{u(A)\log x}.
\]
These mandatory rows number at most $N_0+x/\log x$, since the second group consists of distinct integers at most $x/\log x$. On the other hand the product of a tuple is at least $u(A)/(1+\theta)^h$. Every omitted integer from Lemma~\ref{supply} therefore exceeds $x/((1+\theta)^h\log x)$. Their total weight is $O(\log\log x)$. Thus already at a size $o(x)$ we retain the required harmonic mass.

\begin{proof}[Proof of Theorem~\ref{main}]
Start each $w_A$ at its mandatory count and increase these numbers one unit at a time in any order up to $W_A$. If $\max A=j$, a unit increase changes the total size by
\begin{equation}\label{increment}
                  \prod_{a\in A}n_a-(b_*-j+1)n_j .
\end{equation}
Indeed one pattern is added per tuple, but every switch $i\ge j$ loses a row at every prime of bin $j$. The change can be negative. Every positive change is $O(x/\log^3 x)$, since for at least three bins \eqref{bin} gives three logarithmic savings from $u(A)\le x$, and for one or two bins the product is at most $x^{1-2\eta}$.

By \eqref{overhead} we start below $\eps x$ and by Lemma~\ref{supply} we finish above $(c-\eps)x$. Stop just before the first step reaching or exceeding $k$. The gap is bounded by that positive step, so Lemma~\ref{adjust} fills it. The mandatory rows give weight at least $(r-\eps/2)\log x-O(\log\log x)\ge(r-\eps)\log x$.

Taking $x=\lceil k/(c-\eps)\rceil$ gives the upper bound for $m(k)$ and the lower bound for $R(k)$ on letting $\eps\downarrow0$. For $R_{\le x}$ choose $k=\lfloor cx/2\rfloor$. Lemma~\ref{available} supplies all reverse inequalities, using $k\le |U_{m(k)}|$ for the minimum. By taking successively smaller fixed tolerances beyond their respective thresholds we obtain a single sequence of sets with $\max S\sim k/c$ and $w(S)\sim r\log k$.
\end{proof}

\section{Counting under a cutoff}\label{sec:density}

The freedom in the multipliers remains after the size has been fixed. We exploit it by using about the same proportion of the optional multipliers at every tuple. Write
\[
        H_2(u)=-u\log u-(1-u)\log(1-u),\qquad 0\log0=0.
\]

\begin{theorem}\label{density}
If $k/x\to t\in(0,c)$, then
\[
                 \log\bigl([z^k]P_x(z)\bigr)\sim cxH_2(t/c).
\]
The same holds when counting only sets with $w(S)\ge(r-\gamma)\log x$ for any fixed $\gamma>0$.
\end{theorem}
\begin{proof}
The upper bound follows from $\binom{|U_x|}k$ and Lemma~\ref{available}. Fix $0<\eps<\min(t,c-t,\gamma)$ and use the construction of Section~\ref{sec:adjust}. For each type let $v$ be its number of nonmandatory multipliers per tuple. Order its increments by the fractions $i/v$, $1\le i\le v$, merging these lists in increasing order and breaking ties by type. Types with $v=0$ have no increments.

At the stopping point of the proof of Theorem~\ref{main}, let $\xi$ be the fraction of the next step. Then the number $u$ of increments taken at each type satisfies $|u-\xi v|\le1$. In the following sums and products each tuple occurs separately. Put $B=\sum v$. By Lemma~\ref{supply}, the mandatory count and \eqref{overhead},
\[
          (c-\eps/2)x-o(x)\le B\le |U_x|,\qquad
          k=\sum u+o(x)=\xi B+o(x).
\]
Here the optional adjustment is $o(x)$ by \eqref{increment}.

For each tuple choose independently any $u$ of its $v$ multipliers. All controls and the size adjustment can be kept fixed. Factoring out the primes of the tuple recovers the choices, so this gives $\prod\binom vu$ distinct sets, all with the required weight. For $v>0$ integration of $\log s$ between successive integers gives
\[
          \log\binom vu=vH_2(u/v)+O(\log(v+1)).
\]
By concavity the total error is $O(N_0\log(1+B/N_0))=o(x)$. For fixed $K$ the terms with $v\le K$ have total weight $\sum_{v\le K}v\le KN_0=o(x)$. In the others $|u/v-\xi|\le1/K$. Uniform continuity of $H_2$, followed by $K\to\infty$, gives a log count at least $BH_2(k/B)+o(x)$. Letting $\eps\downarrow0$ proves the assertion.
\end{proof}

\begin{corollary}\label{cutoff}
For every fixed real $z>0$,
\[
             \lim_{x\to\infty}\frac{\log P_x(z)}x=c\log(1+z).
\]
Under probabilities proportional to $z^{|S|}$, the probability that $|S|/x$ differs from $cz/(1+z)$ by more than any fixed positive amount is exponentially small in $x$. Both assertions hold with the weight restriction of Theorem~\ref{density}.
\end{corollary}
\begin{proof}
For either polynomial the upper bound is $(1+z)^{|U_x|}$. Take the single term with $k/x\to cz/(1+z)$ for the lower bound. At $u=z/(1+z)$ we have $H_2(u)+u\log z=\log(1+z)$.

Writing $P$ for either polynomial, for $a>cz/(1+z)$ and $v>0$ we have
\[
                \Pr(|S|\ge ax)\le e^{-vax}P(ze^v)/P(z).
\]
The limiting logarithm divided by $x$ is $-va+c\log((1+ze^v)/(1+z))$. It vanishes at zero and has negative derivative there, so a small fixed $v>0$ gives the bound. For $a<cz/(1+z)$ take $v<0$ and the lower tail.
\end{proof}
In particular Erd\H os's variable-size count is $2^{cx+o(x)}$, and almost all these sets have size $(c/2+o(1))x$.

\section{Reciprocal sums and equality in Simpson's bound}\label{sec:slack}

The construction under a cutoff uses many more rows than the lower bound \eqref{simpson} requires. How much of the reciprocal sum could we retain if we required equality? There are two distinct ways to impose the restriction. We may take the best divisors of a number of prescribed cost, or insist that the chosen set be irreducible and its own lcm have that cost.

\subsection{The divisor bound}

Let $U(k)$ be the largest sum of reciprocals of the $k$ smallest divisors greater than one of an integer $N$ with $F(N)=k-1$ having at least $k$ such divisors. The maximum exists by \eqref{prod} or $N\le2^{F(N)}$ and Theorem~\ref{max}. We read the bound in \"Ozt\"urk \cite[\S8]{Ozturk} as taking the $k$ largest reciprocals, in accordance with the discussion of the first $k$ divisors there. For example at $N=24$ and $k=6$ these divisors are $2,3,4,6,8,12$. They already contain the five-modulus cover, so taking them all does not give an irreducible set. The following answers his Problem~8.3.

\begin{proposition}\label{relax}
For $k\ge5$ we have $R(k)\le U(k)$, and
\[
       U(k)=r\log k+\tfrac12\log\log k+O(1),\qquad
       U(k)-R(k)=o(\log k).
\]
\end{proposition}
\begin{proof}
Multiply the lcm by a power of two until the cost is $k-1$. Every original modulus remains a divisor. Taking the smallest divisors only increases the weight.

Put $Y=\sqrt{k\log k}$ as before. For $Z=Y$ or $Y/2$, eventually $Z>\sqrt k$. The harmonic sum on integers from 2 through $k$ with prime factors at most $Z$ is, by the subtraction in Lemma~\ref{available},
\[
       2\log k-\log Z-(\log k)\log\frac{\log k}{\log Z}+O(1).
\]
Writing $L=\log k$ and $\log Z=L/2+v$, we have $v=\tfrac12\log L+O(1)$ and
$L\log(L/\log Z)=L\log 2-2v+O(v^2/L)$. This yields the stated expansion. At $Z=Y$ terms with larger primes cost $O(1)$ by the argument of Lemma~\ref{available}, and the chosen divisors above $k$ cost at most one.

For the lower bound take $N_*=\lcm(1,\ldots,\lfloor Y/2\rfloor)$. Its cost is $(1/4+o(1))k$ by \eqref{pnt}, since powers of exponent at least two contribute at most $O(Y\log Y)$ by summing over bases through $\sqrt Y$ and at most $\log_2 Y$ exponents. Fill the remaining cost with twos. The resulting number has more than $k$ divisors for large $k$, already by pairing its binary powers with 1 and 3. For $Z=Y/2$ a missing smooth integer through $k$ must contain a power above $Z$ at some $p\le Z$. Charging the first such power per prime costs at most $H(k)\pi(Z)/Z=O(1)$. All available divisors through $k$ are among the first $k$ nontrivial divisors. Theorem~\ref{main} now gives the gap estimate.
\end{proof}

\subsection{Equality for the actual lcm}

Write $R_{=}(k)$ for the maximum on irreducible $k$-sets satisfying $F(\lcm S)=k-1$. Write $\gamma_{\rm E}$ for Euler's constant.

\begin{theorem}\label{tight}
For $Y=\sqrt{k\log k}$,
\[
\begin{aligned}
 R_{=}(k)&=\sum_{p\le Y}\frac{H(p-1)}{p-1}+o(1)\\
         &=\tfrac12\log k+(\tfrac12+\gamma_{\rm E})\log\log k+O(1).
\end{aligned}
\]
\end{theorem}
\begin{proof}
By \eqref{hall} we can match the $p-1$ copies of every digit to different incident rows even after omitting the largest row. Under equality this leaves only that row unmatched. It contributes at most $1/(k+1)$. The rows matched to $p^j$ are distinct multiples of $p^j$, so their total weight is at most $H(p-1)/p^j$.

For $j\ge2$ the sum of these bounds over all primes converges, since it is $\sum_p H(p-1)/(p(p-1))$. For $j=1$ the weight per unit cost
\[
                        f(p)=\frac{H(p-1)}{p(p-1)}
\]
decreases, since $H(n)/n$ decreases. The first powers through $Y$ cost $C_Y=\sum_{p\le Y}(p-1)=k+o(k)$. Compared with taking all these powers, any omitted cost below $Y$ loses at least $f(\lfloor Y\rfloor)$ per unit, and any extra cost above gains at most $f(\lfloor Y\rfloor)$ per unit. Thus the excess is at most
\[
                 (k-C_Y)_+\,O(\log Y/Y^2)=o(1).
\]
Including all higher powers adds at most their full sum, whose tail at primes above $Y$ is $o(1)$. Summing the geometric series at each remaining prime gives the first upper bound.

Conversely fix $0<\eps<1/2$. Take all powers through $(1-\eps)Y$, of cost $((1-\eps)^2+o(1))k$ by \eqref{pnt} and the higher-power estimate above. Fill to $k-1$ with further binary digits. In increasing order of prime and then power use the moduli $p^jd$ for $1\le d<p$. Every prime power of $d$ is earlier. Append the whole lcm as a terminal row, which alone on the empty support is irreducible. The largest prime occurs once and its complementary factor exceeds it because of the extra binary powers, so the terminal modulus is distinct. Lemma~\ref{extend} applies and the cost is exact.

The omitted higher powers contribute $o(1)$ by convergence. The missing first powers cost $O(\eps)+o(1)$ by bounding each term by $O(\log Y/Y)$ and using \eqref{pnt} on $((1-\eps)Y,Y]$. Let $\eps\downarrow0$. Finally $H(p-1)=\log p+\gamma_{\rm E}+O(1/p)$ by integral comparison. Replacing $p-1$ in the denominator by $p$ costs $O(1)$, so \eqref{mert} gives $\log Y+\gamma_{\rm E}\log\log Y+O(1)$ as claimed.
\end{proof}

\subsection{How much slack is needed?}

\begin{proposition}\label{slack}
For every irreducible $k$-set put $d=k-F(\lcm S)$. Then
\[
             w(S)\le\tfrac12\log k+c\log d+O(\log\log k).
\]
In particular any sequence with $w(S)\sim r\log k$ has $d=k^{1-o(1)}$.
\end{proposition}
\begin{proof}
Use the same matching, now leaving $d$ unmatched rows. Discard rows above $k$ and those involving primes above $Y$ at bounded cost. Rows through $d$ with all primes at most $\sqrt d$ cost at most $r\log d+O(1)$ by Lemma~\ref{available}. For each $\sqrt d<p\le Y$ charge all multiples up to $p^2$, whether present or not. By \eqref{mert} this costs at most
\[
             \sum_{\sqrt d<p\le Y}\frac{H(p)}p
                 \le\log Y-\tfrac12\log d+O(\log\log k),
\]
also for bounded $d$ by absorbing the lower endpoint in the error.

Every remaining row exceeds $d$, so the unmatched ones cost at most one. Higher digits cost $O(1)$ as before. At most $\sum_{q\le\sqrt d}(q-1)\le d$ rows are matched to first digits of primes through $\sqrt d$, costing at most one more. For $q>\sqrt d$ each remaining row matched to the first digit of $q$ exceeds $q^2$, whether or not $q$ is its largest prime factor. These rows cost at most $\sum_{q\le Y}1/q=O(\log\log k)$. Combining the estimates gives the result since $r-1/2=c$ and $d\le k$.
\end{proof}

Thus equality for reciprocal maximizers, observed through size nineteen by \"Ozt\"urk \cite[\S8]{Ozturk}, cannot persist. With a dense cutoff we can say more. Splitting at $x^{1/4}$ gives
\[
 F(\lcm S)\le\sum_{p\le\sqrt x}(p-1)\left\lfloor\frac{\log x}{\log p}\right\rfloor
       \ll \sqrt x\log x+x/\log x .
\]
Indeed above the split there are at most three powers per prime, and below it we may sum over integer bases. When $k/x$ has a positive limit this leaves $k-o(k)$ rows unmatched. At the greatest possible modulus, in contrast, the matching leaves exactly one.

\end{document}